\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}

\title{Optimal Stopping from Expected Maxima, Four Offers:\\A Second Mean Strictly Helps}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Four i.i.d.\ nonnegative offers come from an unknown law, and a gambler who stops at one of them knows $\mu_4$, the expected maximum of the four offers. We show that knowing also $\mu_2$ strictly improves the worst-case ratio, which answers for $n=4$ a question left open for even horizons. With $\mu_4=1$ the best worst-case guarantee with one known mean is at most $0.80112612<0.80113$, and with both means known it is at least $0.80113$; the value with full information is about $0.80121$. The upper bound is an exact rational certificate from a prior on $15$ laws; the lower bound is a computer-assisted certificate with stored dual multipliers.
\end{abstract}

\section{Model and result}

Offers $X_1,\dots,X_4$ are i.i.d.\ nonnegative from an unknown law $F$. Write $\mu_j=\E\max(X_1,\dots,X_j)$. The gambler observes the offers one at a time and stops at one of them (rules may be randomized and adaptive); the last offer is taken if no earlier one was. For a set $S$ of known means, $P_4(S)$ is the largest guarantee, over rules, of the worst ratio $\E[X_\tau]/\mu_4$ over all laws with the given means; we scale $\mu_4=1$.

\paragraph{Previous best bounds.} For $n=2$ the value is $(2+\sqrt2)/4=0.85355$ with both means known \cite{S26}; the one-mean value there is at most $332/389=0.85347$ in \cite{S26}, and a prior on $11$ laws gives $0.85278$, so the value in \cite{S26} is not tight (not part of the checks below). The question whether knowing also $\mu_2$ strictly improves the ratio for even horizons is left open in \cite{S26}.

\begin{theorem}\label{thm:main}
With $\mu_4=1$: $P_4(\{4\})\le0.80112612<0.80113\le P_4(\{2,4\})$. The value with full information is about $0.80121$. In particular a second mean strictly helps at horizon $4$.
\end{theorem}

\paragraph{Scope.} Horizon $n=4$ only; the question for all even $n$ is not settled. The gap between the two certified values is $3.9\cdot10^{-6}$, and the exact value of $P_4(\{2,4\})$ lies between $0.80113$ and about $0.80121$. The upper bound is an exact rational certificate; the lower bound is a computer-assisted certificate (stored dual multipliers, integer coefficients, floating-point grid minima with a priori rounding bounds).

\section{Upper bound for one mean: $0.80112612$}

Choose a prior on $15$ laws on $16$ common support points. Each law has a base part with expected maximum $M_i\le1$ and, with probability $q\to0$ per offer, a huge value that raises the expected maximum of four offers to exactly $1$ (value $(1-M_i)/4$ per draw seen in the limit, as in the corresponding device of \cite{S26}); for finite $q$ the laws are genuine distributions with $\mu_4=1$. For every rule the worst-case ratio is at most its expected ratio under the prior, so the best worst-case ratio is at most the Bayes value of the prior. The Bayes-optimal adaptive rule conditions on the posterior over the $15$ laws; exact backward induction over the multisets of rejected offers gives $0.8011261136\ldots$. An independent exact computation over ordered histories, also with finite $q=10^{-9}$, gives $0.801126114369<0.80112612$.

\section{Lower bound for two means: $0.80113$}

Scale $\mu_4=1$ and put $\rho=\mu_2$. For $\rho\le0.505$ take the first offer larger than $1$: the guarantee is at least $(1-\sqrt{2\rho-1})^2\ge0.81$, and for $\rho\ge0.91$ a cost recursion gives at least $0.8059$ (these are the bounds of \cite{S26}). For $0.505\le\rho\le0.91$ use the rule with independent random thresholds $C_1>C_2>C_3$ that depend on $\rho$ only: accept the first offer above the current threshold, and always accept the fourth. With $a_t=P(X<C_t)$ and $S_t=\prod_{i<t}a_i$ the reward is $\sum_tS_t\,\E[X;X\ge C_t]$ ($C_4=0$), which is linear in $1-F$ for fixed $a$.

The constraints on $F$ are $\int(1-F^2)=\rho$, $\int(1-F^4)=1$, $\E(1-F(C_t-))=1-a_t$ and monotonicity (used through the moments $1,2,4$ between neighbouring cells). The Lagrange multipliers are multi-affine in $a$ (the multiplier of step $t$ does not depend on $a_t$, the one of the four-offer constraint does not depend on $a_1$), so for fixed values of $F$ the Lagrangian is multi-affine in $(a,\rho)$ and its minimum over a box is attained at the corners. A branch and bound over $(a,\rho)$-boxes closes $133$ contiguous $\rho$-intervals covering $[0.505,0.91]$ with $2{,}828$ leaf boxes, each with a stored dual certificate (multipliers rounded to multiples of $2^{-40}$).

\section{Checks}

The checking program verifies all $133$ interval certificates with exact integer coefficients in about $2$ seconds; floating point is used only for the grid minima of the quartics, with an a priori rounding bound, and the cover of the $\rho$-range and of each box is checked exactly. The minimum certified bound is $0.80113006\ge0.80113$. Corrupted thresholds or multipliers lower the bound to about $0.796$ to $0.798$, and a removed leaf is detected. Random laws and a local search over laws against the rule found no law below $0.8011664$ (the worst reward found, at $\rho=0.6129$, lies above the certified $0.80113$). The certificates, the prior and the programs are in the repository \url{https://github.com/ssenge/LAIF} under \texttt{laif/optimal-stopping-expected-maxima-four-offers}.

The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{S26} Optimal stopping from expected maxima. Hexagon 2612.02574, 2026.
\end{thebibliography}
\end{document}